\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,newtxtext,newtxmath,microtype,tikz}
\ifdefined\pdfglyphtounicode\InputIfFileExists{glyphtounicode-cmex.tex}{}{}\fi
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The transfer complexity of matrix multiplication},
  pdfauthor={Kenny Daniel}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\MM}{\mathsf{MM}}
\newcommand{\lead}[1]{\par\medskip\textbf{#1}\enspace\ignorespaces}
\definecolor{ink}{HTML}{184E5A}
\definecolor{wash}{HTML}{EAF2F3}
\begin{document}

\begin{center}
{\LARGE The transfer complexity of matrix multiplication\par}
\medskip
{\large Kenny Daniel}\\[2pt]
{\small\texttt{platypii@gmail.com}}
\end{center}

\begin{center}
\begin{minipage}{0.85\linewidth}
\begin{abstract}
\normalsize
\noindent
We determine how much data must move between fast and slow memory to
multiply matrices of any shape, up to subpolynomial factors. We show that
for square matrices $R$ times the size of fast memory, the minimum traffic
is $R^{1/8+o(1)}$ words per output entry. Recursive algorithms over
$\mathbb C$ were known to achieve this exponent, but earlier lower bounds
for fast multiplication depended on the structure of the algorithm. We
prove the matching lower bound for every algorithm computing the formal
product over any field, even with unlimited recomputation. We build on
the tensor geometry behind OpenAI's recent proof that the matrix
multiplication exponent is $9/4$~\cite{oai}. We verify the bounds in Lean.
\end{abstract}
\end{minipage}
\end{center}

\section{The minimum traffic for matrix multiplication}
On a GPU, large matrices reside off chip, but arithmetic uses data held
on chip. Recomputing a discarded result can save a write and a later read.
Can extra arithmetic keep traffic within a constant factor of reading
both inputs and writing the output once?

For $n\times n$ matrices, let $R=n^2/M$, where fast memory holds
$M$ words.
One pass costs three words per output entry. Classical multiplication
requires $\Omega(\sqrt R)$~\cite[Corollary~6.2]{hk}, but that bound
relies on forming all $n^3$ products $X_{ih}Y_{hj}$. Fast algorithms
can multiply linear combinations of entries instead.

Lai~\cite[Corollary~5]{lai} showed that recursive algorithms over
$\mathbb C$ can bring the exponent of $R$ arbitrarily close to $1/8$.
We prove that no algorithm in either of the two models below can
beat that exponent. Even with unlimited arithmetic, no fixed number
of passes suffices as $R$ grows.

For two 16 GiB square matrices, one pass moves 48 GiB. With 128 MiB
on chip and four bytes per word, the formal product needs at least
92.38 GiB of traffic. Section~\ref{finite} explains when this applies to rounded kernels.

The supplement gives details of the rectangular bound and proofs for
Sections~\ref{finite}--\ref{scope}. It accompanies the Lean proofs at
\href{https://github.com/platypii/math}{\textcolor{ink}{\texttt{github.com/platypii/math}}}.

\lead{The memory model.}
The entries of $X$ and $Y$, of shapes $r\times k$ and $k\times m$,
start at distinct slow addresses. All other words start at zero.
All arithmetic uses the $M$ fast registers. Only transfers access
slow memory. Each reads one word into a register or writes one back.
The entries of $XY$ must end at distinct slow addresses and may
overwrite inputs.

\lead{Formal products.}
Over a field $K$, a fixed schedule may copy words, load constants,
scale, add, subtract and multiply. Instructions and addresses are
fixed in advance. Outputs must agree with $XY$ as polynomials.
This matters over finite fields, where different polynomials can
agree on every input, as $x^2$ and $x$ do over $\mathbb F_2$.
Let $Q_K$ be the minimum number of transfers.

\lead{Adaptive real products.}
A real program may randomize, branch and choose addresses based on
the data. For each fixed seed there are only countably many finite
paths. Each fixes the instructions, addresses and output locations.
Register updates must be twice continuously differentiable ($C^2$)
near the arguments used on each path (Section~\ref{paths}).
For fixed $0<\delta\le1$, let $Q_{\rm ad}$ be the infimum of
worst-case expected traffic among programs returning the exact
product with probability at least $\delta$ on every input.

\begin{theorem}[Square products]\label{main}
For $n\times n$ matrices and $M\ge2$, put $R=n^2/M$. For either
$Q=Q_K$ or $Q=Q_{\rm ad}$, uniformly in the field,
\[
      Q/n^2=R^{1/8+o(1)}\qquad\text{as }R\to\infty.
\]
\end{theorem}
When fast memory holds one row, $M=n$ gives $R=n$ and the
optimum is $n^{17/8+o(1)}$ transfers. Classical multiplication requires $\Omega(n^{5/2})$.
Section~\ref{upper} gives matching exponents for every rectangular shape.

\lead{Achieving the exponent.}
Divide each matrix into square tiles of $\Theta(M)$ words, leaving
room for two tiles and scratch space. Treat each tile as a single
entry. The grid has side $\Theta(\sqrt R)$, so the arithmetic
exponent $9/4$~\cite{oai} gives the following traffic per output entry.
\[
 \frac{\overbrace{(\sqrt R)^{9/4+o(1)}}^{\text{operations on tiles}}
       \ \times\ \overbrace{O(M)}^{\text{words per operation}}}
      {\underbrace{MR}_{\text{output entries}}}
 = R^{1/8+o(1)}.
\]

Split the execution into \emph{phases} of at most $M$ transfers.
A phase can do unlimited arithmetic, so an operation count alone
cannot tell us how many phases we need.
How much of $XY$ can one phase create? In OpenAI's tensor geometry~\cite{oai}, $XY$ has
value $n^{9/4}$. We bound each phase's contribution by $O(M^{9/8})$,
the order attained by a tile product.

\lead{Beyond recursive algorithms.}
Ballard et al.~\cite{expansion,rectexpansion} and Scott~\cite[Theorems~6--7]{scott}
bound traffic for classes of recursive algorithms. For the stationary
recursions Lai~\cite[Theorem~3, Remark~4 and Corollary~5]{lai} obtains
from minimal rank decompositions, Scott's matching lower bound assumes
no recomputation. Bounds allowing recomputation cover Strassen~\cite{recompute},
Strassen-like algorithms with $2\times2$ base cases~\cite{nissim}
and hybrids~\cite{hybrid}. Other bounds count prescribed products~\cite{sdh,nested}.

\section{Finding the product in an arbitrary program}\label{paths}

When a phase updates a partial dot product from $s$ to $s+xy$,
only $xy$ is new. To make the same distinction in programs that
never form dot products, replace $X,Y$ by $uX,vY$ for formal
variables $u,v$. The answer becomes $uvXY$. We can discard terms
containing $u^2$ or $v^2$ since they cannot contribute to $uv$.
Multiplying $c+ux+vy+uvz$ by $c'+ux'+vy'+uvz'$ gives the mixed coefficient
\[
 \underbrace{cz'+c'z}_{\text{carried forward}}
 \quad+\quad
 \underbrace{xy'+x'y}_{\text{created here}}.
\]
The old mixed coefficients enter linearly. The new terms are bilinear
since $x,x'$ are linear in $X$ and $y,y'$ in $Y$.

To bound the new terms a whole phase can create, count its
$a_j$ incoming and $b_j$ outgoing words.
\begin{center}
\begin{tikzpicture}[font=\small,>=stealth,line width=.65pt]
 \node[fill=wash,draw=ink,rounded corners=1pt,minimum height=1.48cm,
   minimum width=4.8cm,align=center] at (0,0)
   {\textbf{Phase $j$}\\Unlimited arithmetic};
 \foreach \y/\lefttext/\righttext in
 {.43/{Registers at entry}/{Registers at exit},-.43/{Words read}/{Words written}}{
   \draw[->,ink] (-4,\y) node[left,text=black]{\lefttext} -- (-2.4,\y);
   \draw[->,ink] (2.4,\y) -- (4,\y) node[right,text=black]{\righttext};
 }
\end{tikzpicture}
\end{center}
Count registers at internal boundaries. For each distinct slow
address read, count its entry value even if overwritten before
the first read. For each address written, count its exit value.
Thus $q_j$ transfers give $a_j+b_j\le q_j+2M$ and $a_j,b_j\le q_j+M$.

The incoming words supply two lists of coefficients, $A_jX$ for
$u$ and $B_jY$ for $v$. From these lists the phase creates new
mixed coefficients $T_j(A_jX,B_jY)$ in its outgoing words.
Later phases carry them to the answer by a linear map $E_j$.

\begin{lemma}[Phase decomposition]\label{phase}
For a formal product, or a real path whose values and first two
derivatives agree with the product at one point, there are bilinear $T_j\colon K^{a_j}\times K^{a_j}\to K^{b_j}$
and linear $A_j,B_j,E_j$ such that
\begin{equation}\label{sum}
                     XY=\sum_j E_j T_j(A_jX,B_jY).
\end{equation}
Here $K=\mathbb R$ for a real path.
\end{lemma}

\begin{proof}
For formal programs the multiplication rule above applies throughout
each phase~\cite[Lemma~2.4]{oai}. Addition and copying preserve the
split, so by induction each phase carries old terms forward linearly
and creates a bilinear function of the two lists.

For a real path, vary the inputs around the point of agreement.
The same product appears at every base point $(X_0,Y_0)$ since
\[
 (X_0+uX)(Y_0+vY)
 = X_0Y_0+uXY_0+vX_0Y+uv\underbrace{XY}_{\text{full product}}.
\]
The mixed derivative $\partial_u\partial_v$ at zero replaces the
$uv$ coefficient. For a phase $f$ with incoming values $c$, first
derivatives $x,y$ and mixed derivatives $z$, the chain rule gives
\[
 z_{\rm out}=\underbrace{Df(c)z}_{\text{carried forward}}+
              \underbrace{D^2 f(c)[x,y]}_{\text{created here}}.
\]
The initial mixed terms vanish. Following the terms created in
phase $j$ through later linear maps, including copies of untouched
words, defines $E_j$. The contributions sum to $XY$.
\end{proof}

On any path satisfying Lemma~\ref{phase}, each input must be read
before it is overwritten or it could never appear in $XY$. Every
output needs a write because an untouched word has zero mixed term.

Correctness at one point is weaker. A program can return zero on
seeing $X=0$ and skip $Y$. Its answer is right but its mixed
derivative is wrong.
For each fixed seed, such exceptions have measure zero.

We assume a fixed seed law and jointly measurable success and
traffic in seed and input. Fix a seed and one of its countably many
finite paths. Data enter only through memory. Ignoring tests, even
at ties, leaves a $C^2$ function near the arguments used. For partial
updates, take a countable subcover of these neighborhoods and fix
a $C^2$ extension on each. A finite path still has only countably
many choices.

Let $g$ be the error in one output. If $g=0$ but a partial derivative
is nonzero, the zero is isolated along that coordinate line. Each
line has at most countably many such zeros, so Fubini's theorem
gives a null set. Repeat for each first derivative of $g$. Outside
the union of these null sets over all outputs and paths, every
correct path agrees through second order.

\section{Bounding the contribution of a phase}\label{value}

The phases run in sequence, but we can compute their new mixed terms
in parallel because~\eqref{sum} gives the inputs to each $T_j$ directly
in terms of $X$ and $Y$.

Running the $T_j$ on separate inputs with separate outputs gives
their \emph{direct sum}. Feeding them $A_jX,B_jY$ and combining
their outputs via $E_j$ is a \emph{restriction}. By Lemma~\ref{phase}
it recovers matrix multiplication $\MM_{r,k,m}$.
If a measure $\phi$ adds on direct sums and cannot increase under restriction,
\[
 \phi(\MM_{r,k,m})\le\phi\Big(\bigoplus_j T_j\Big)=\sum_j\phi(T_j).
\]
For $a_j=b_j=d$ we need $\phi(T_j)\le d^{9/8}$, the scale of a
product of two tiles of side $\Theta(\sqrt d)$. Asymptotic
tensor rank can exceed this limit~\cite[Theorem~1.1]{auxiliary}.
OpenAI's tensor geometry~\cite{oai} lets us exploit the way
matrix multiplication shares indices.

A bilinear map has a three-dimensional array of coefficients, its
\emph{tensor}. Entry $(i,h,\ell)$ gives the coefficient of $x_i y_h$
in output $z_\ell$. Compare the tensor of the whole product (left) with
the tensor of one phase (right).

{\centering
\begin{tikzpicture}[x=1cm,y=1cm,tip/.style={circle,draw,fill=white,inner sep=1pt,minimum size=6mm},
  every node/.style={font=\small},line width=.65pt]
\foreach \x in {0,7}{
  \begin{scope}[xshift=\x cm]
  \coordinate (a) at (-1.42,0);
  \coordinate (b) at (1.42,0);
  \coordinate (c) at (0,1.45);
  \ifnum\x=0
    \draw (a) -- node[below] {$k$} (b) -- node[right] {$m$} (c) -- node[left] {$r$} (a);
    \node[tip] at (a) {$X$}; \node[tip] at (b) {$Y$}; \node[tip] at (c) {$Z$};
  \else
    \coordinate (o) at (0,.49);
    \draw (a) -- node[above] {$u_X$} (o) -- node[above] {$u_Y$} (b);
    \draw (o) -- node[right] {$u_Z$} (c);
    \node[tip] at (a) {$a_j$}; \node[tip] at (b) {$a_j$}; \node[tip] at (c) {$b_j$};
    \node[fill=white,draw,inner sep=2pt] at (o) {$T_j$};
  \fi
  \end{scope}
}
\end{tikzpicture}\par
}

On the left, each index in $X_{ih}Y_{h\ell}$ contributing to $Z_{i\ell}$
is shared by two matrices. For example, $h$ links $X$ and $Y$ and
has $k$ choices. On the right, the three indices of $T_j$ range
independently over $a_j,a_j,b_j$ choices. The center stores the
coefficient for each triple.

Place $X,Y,Z$ at the tips. With unit arms, an index spanning distance
$w$ with $d$ choices contributes $d^{w/D}$, where $D=8/3$
(Lemma~\ref{price}). A shared index spans two arms, giving exponent
$2/D=3/4$. A phase index spans one, giving $1/D=3/8$. The linear
map at the center cannot increase the value. Thus for squares,
\begin{equation}\label{squareprice}
 \underbrace{n^{9/4}}_{\text{whole product}}
 \ \le\ \sum_j \underbrace{(a_j^2 b_j)^{3/8}}_{\text{bound for phase }j}.
\end{equation}
Let $T$ count transfers in one execution satisfying Lemma~\ref{phase}.
Cutting after every $M$ transfers gives $a_j,b_j\le2M$, so
\[
 \lceil T/M\rceil\ge n^{9/4}/(2M)^{9/8}=(R/2)^{9/8}.
\]
Hence $T=\Omega(n^2R^{1/8})$ as $R$ grows. Section~\ref{upper}
passes to expectations. Unequal arms give the rectangular bound.

\begin{lemma}[Weighted phase bound]\label{price}
For $Z=XY$, $(d_X,d_Y,d_Z)=(m,r,k)$ and arm lengths $u_i>0$, set
\[
 S=\sum_i u_i,\quad D=S-\Big(\sum_i u_i^{-1}\Big)^{-1},\quad
 \theta_i=(S-u_i)/D,\quad p=S/D.
\]
Then over every field,
\[
 \prod_i d_i^{\theta_i}\le\sum_j a_j^{(u_X+u_Y)/D} b_j^{u_Z/D}.
\]
\end{lemma}

The exponent for each index is its length divided by $D$. The edge
opposite tip $i$ spans the other two arms and has length $S-u_i$.

\begin{proof}
To use tensor geometry we can work over the algebraic closure of
a finite field. Indeed, reduce the ring generated by the coefficients
in~\eqref{sum} modulo a maximal ideal~\cite[proof of Lemma~2.5]{oai}.
This preserves the identity since the product tensor uses only zeros and ones.

The contact tripod~\cite[Lemma~3]{rect} from OpenAI's tensor
geometry~\cite[Proposition~8.1]{oai} supplies a spectral point
$\phi$. Besides the two rules above, $\phi$ multiplies on tensor
products, which combine independent indices into pairs. In the
notation of those results, a bit shared by all tips has price $D$.
For price $P$ set $\phi=2^{P/D}$, with $\phi(0)=0$.

A shared index with $d$ choices is a wire, the identity matrix
$\sum_{\ell=1}^d e_\ell\otimes e_\ell$ on the two sites sharing it,
with trivial factors elsewhere. A wire of length $w$ has price
$w\log_2 d$, hence value $d^{w/D}$. The three triangle wires
enforce equality of the row, inner and column indices. Their
tensor product is therefore $\MM_{r,k,m}$, of value
$\prod_i d_i^{\theta_i}$.

Adding the center as a fourth site with the same divisor $D$
gives a positive power of a spectral point, still monotone and
multiplicative. It agrees with $\phi$ when the center is
trivial~\cite[Definition~2.6]{auxiliary}. Start with three wires
of sizes $a_j,a_j,b_j$. At the center send basis vector $(i,h,\ell)$
to the scalar $(T_j)_{ih\ell}$. This linear map leaves $T_j$ at
the tips~\cite[Lemma~3.1]{auxiliary}, so its value is at most the
product of the wire values, $a_j^{u_X/D}a_j^{u_Y/D}b_j^{u_Z/D}$.
Back at three sites, we use additivity to sum over phases.
\end{proof}

\section{From squares to rectangles}\label{upper}
A matrix--vector product takes only $\Theta(n^2)$ transfers for a
matrix of side $n$. Even rereading the vector for every row costs
only as much as reading the matrix. For a batch of vectors,
the largest matrix still determines the exponent up to a threshold.

Choose the tile scale $s$ to fit both fast memory and the shortest
dimension. The grid has sides $d_i/s$ for $(d_X,d_Y,d_Z)=(m,r,k)$.
Write $H$ for the longest side and $x_i$ for the natural logs of the sides.
\[
 s=\min(r,k,m,\sqrt M),\qquad H=\max_i d_i/s,\qquad x_i=\log(d_i/s).
\]
The number of arithmetic operations on the grid determines how
many tiles the algorithm moves. Optimizing the phase weights gives
the same exponent even for programs that never form tiles.
Sort the $x_i$ as $a\ge b\ge c$ and let $\omega(x)$ be the arithmetic
exponent for dimensions $N^a,N^b,N^c$.
\[
 \sup_u\sum_i\theta_i x_i=\omega(x)=
 \begin{cases}
 a+b & \text{if }c(a+b)\le ab,\\
 (ab+ac+bc)^2/(4abc) & \text{otherwise}.
 \end{cases}
\]
In the first case the largest matrix determines the exponent.
For example, if the two longest grid sides each have $t$ tiles,
this holds up to $\sqrt t$ tiles on the third side.

Cauchy--Schwarz gives the first equality.
The second combines the arithmetic upper bounds of
Uzna\'nski~\cite{uznanski} and Amanov, van den Berg and Zuiddam~\cite{allfields}
with the lower bound of Vassilevska Williams~\cite[Theorem~1]{rect}.

\begin{theorem}[Rectangular products]\label{grid}
For positive dimensions and $M\ge2$, set
\[
 V=s^2\exp(\omega(x)),\qquad
 L=\max\left\{rk+km+rm,\frac{3V}{4\cdot2^{9/8}}\right\}.
\]
For every $\varepsilon>0$ there is a uniform $C_\varepsilon$ such that
\[
 L\le Q_K\le C_\varepsilon V H^\varepsilon,\qquad
 \delta L\le Q_{\rm ad}\le C_\varepsilon V H^\varepsilon.
\]
Fix any adaptive program, even one with no success guarantee.
For Lebesgue-almost every input, the probability of an exact answer
in fewer than $L$ transfers is zero.
\end{theorem}

\begin{proof}
A bilinear algorithm keeps left and right factors in order, so we
can replace scalars by tiles even though tiles need not commute.
Use tiles of side $\max(1,\lfloor s/2\rfloor)$ at $O(s^2)$ transfers
per operation. Rounding the normalized log side lengths up to a
finite grid gives a uniform bound of $O_\varepsilon(e^{\omega(x)}H^\varepsilon)$
operations. The rounding costs little because
$0\le\theta_i\le1$, so changing $x_i$ by $\Delta$ changes $\omega$
by at most $|\Delta|$.

Let $T$ count transfers in a formal program or a real path agreeing
through second order. Each input needs a read and each output a write.
This suffices when $V=s^2e^{a+b}$, the size of the largest matrix.

Otherwise $c>0$, so $s=\sqrt M$ and $T\ge3M$.
Hence $\lceil T/M\rceil\le4T/(3M)$.
Since $\sum_i\theta_i=2p$, substituting $d_i=\sqrt M\,e^{x_i}$
in Lemma~\ref{price} gives
\[
 \underbrace{M^p\exp\Big(\sum_i\theta_i x_i\Big)}_{\text{product}}
 \le \underbrace{\frac{4T}{3M}}_{\text{phase count}}\,
     \underbrace{(2M)^p}_{\text{value per phase}}.
\]
Cancel $M^p$, use $p\le9/8$ by Cauchy--Schwarz and optimize the
weights to get $T\ge L$.

For each fixed seed, Section~\ref{paths} rules out faster correct
runs except on a null set of inputs. By Tonelli's theorem, for
almost every input such runs have probability zero. Success with
probability $\delta$ therefore costs at least $\delta L$ in expectation.
\end{proof}

For squares with $R\ge1$, $H=\sqrt R$ and $V=M(\sqrt R)^{9/4}=n^2R^{1/8}$.
Letting $\varepsilon$ tend to zero proves Theorem~\ref{main}.

\section{Two 16 GiB matrices on a GPU}\label{finite}

In the GPU example $n=65{,}536$ and $M=2^{25}$. At this size,
Theorem~\ref{grid} gives only the 48 GiB lower bound from reading
both inputs and writing the output. A sharper count and an explicit
schedule put the minimum in the following interval, in words.
\[
 24{,}798{,}844{,}190\ \le\ Q_K(65{,}536;33{,}554{,}432) \le\ 101{,}943{,}299{,}472 .
\]
\begin{center}
\begin{tikzpicture}[x=.037cm,y=1cm,font=\small]
 \fill[wash] (92.383,0) rectangle (379.768,.45);
 \draw[black!55] (0,0)--(400,0);
 \foreach \x in {0,100,200,300,400}
   \draw[black!55] (\x,0)--(\x,-.09) node[below,text=black]{\x};
 \draw[ink,line width=1.15pt] (92.383,.24)--(379.768,.24);
 \draw[ink,line width=1.15pt] (92.383,0)--(92.383,.68)
     node[above right,align=left,text=ink]{\textbf{92.38 GiB}\\Lower bound};
 \draw[ink,line width=1.15pt] (379.768,0)--(379.768,.68)
     node[above left,align=right,text=ink]{\textbf{379.77 GiB}\\Eleven strips};
 \draw[dashed] (48,0)--(48,.68) node[above,align=center]{\textbf{48 GiB}\\One pass};
 \node[ink,fill=wash,inner sep=2pt] at (236,.24) {Range for the minimum};
\end{tikzpicture}

{\small Traffic in GiB for the formal product. The endpoints are rounded.}
\end{center}

The gap between the two endpoints is about a factor of four.
To prove the lower bound, we account for two ways a program can
free a register. It can discard an input and read it again later,
or save a partial result and read that back instead. We track which
phases write each temporary word and which phases use it.

\begin{corollary}[Finite square bounds in the formal model]\label{passes}
For every field and $2\le M\le n^2$, put $q=Q_K(n;M)/n^2$ and $t=1/\sqrt R$. Then
\[
 q\ge\max\left\{4-t^2,\ (2-t)(3-t),\ 2+\tfrac92(1-t)^2,\
                    1-t+\tfrac{11}{5}R^{1/8}\right\}.
\]
In particular $q>3$ whenever $R>1$. A separate count gives $q>6$ for $R\ge300$.
\end{corollary}

The first term rules out one pass as soon as one matrix exceeds
fast memory. At $R=128$ the third gives $q>5.7396$, or over
91.83 GiB. Weighting reads and writes differently when choosing
phase boundaries raises this to 92.38 GiB.

For the upper bound, divide the output into eleven horizontal
strips. Keep one tile of partial sums on chip. Tiles in a strip use
disjoint columns of $Y$, so one read of $Y$ suffices per strip.
They share rows of $X$, which we reread for each tile except for
a few columns kept alongside the sums. In GiB the traffic is
\[
 \underbrace{187.77}_{\text{read }X}
 +\underbrace{11\times16}_{\text{read }Y}
 +\underbrace{16}_{\text{write }XY}
 =379.77.
\]

A rounded kernel inherits the lower bound if removing rounding
gives a formal product with the same storage and transfers. For
instance, accumulating each dot product in any fixed order gives
the required identity. Section~\ref{scope} treats accuracy alone.

\section{Matrix products inside other computations}\label{applications}

By Lemma~\ref{phase}, a matrix product in the mixed derivative can
force traffic even when the program never writes that product.

\emph{Training a linear layer.}
For $b$ examples, let $X,G$ be the $b\times n$ matrices of inputs
and output gradients. The weight gradient $X^\top G$ always has
$n^2$ entries~\cite[Table~1]{dense}. For $M=n$ and $b=\lceil n^\beta\rceil$,
the grid has sides $\sqrt n,\sqrt n,b/\sqrt n$ once $b\ge\sqrt n$.
The third exceeds $n^{1/4}$ when $b>n^{3/4}$. Thus in both models
the transfer exponent stays at two for $0\le\beta\le3/4$, then
rises to $17/8$ at $\beta=1$ (Theorem~\ref{grid}).

\begin{center}
\begin{tikzpicture}[x=11cm,y=18cm,font=\small]
 \fill[wash] (.75,0) rectangle (1,.125);
 \draw[black!45] (0,0)--(1.025,0) (0,-.005)--(0,.14);
 \draw[densely dashed,black!50] (0,.125)--(1,.125);
 \draw[densely dashed,black!60] (.75,0)--(.75,.125);
 \foreach \x/\lab in {0/0,.25/{1/4},.50/{1/2},.75/{3/4},1/1}
   \draw (\x,0)--(\x,-.004) node[below] {$\lab$};
 \node[left] at (0,0) {$2$};
 \node[left] at (0,.125) {$17/8$};
 \node[anchor=west] at (.02,.1) {Transfer exponent};
 \node[anchor=west,text=ink] at (.02,.023) {Output size determines the exponent};
 \draw[ink,line width=1.3pt] (0,0)--(.75,0)
    plot[domain=.75:1,samples=80] (\x,{\x-1+.0625/(\x-.5)});
 \fill[ink] (.75,0) circle (2pt) (1,.125) circle (2pt);
 \node[below] at (.5,-.029) {Batch exponent $\beta$};
\end{tikzpicture}
\end{center}

More generally, for $M=n^{\mu+o(1)}$ with $2\le M\le n^2$, the exponent
is two exactly when $\beta\le1/2+\mu/4$.

Writing only the updated weights leaves the threshold unchanged. A unit
gradient step on $\tfrac12\|XW-Y\|_F^2$ returns $W-X^\top(XW-Y)$.
Even for fixed $W$, perturbing $X$ and $Y$ by $uA$ and $vB$ gives
$A^\top B$ as the coefficient of $uv$. Both products in the update have
the same dimensions up to permutation.

\emph{Causal attention.}
Each of $n$ queries averages the values up to its position using
softmax scores $\lambda\langle q_i,k_h\rangle$ with $\lambda\ne0$.
Let the queries and keys have width $d$ and the values width $w$.
Vary the last $n-j$ queries and first $j$ keys around zero. With a
suitable choice of values, the mixed derivative multiplies an
$(n-j)\times d$ matrix by a $d\times j$ matrix.

Thus a fixed schedule with globally $C^2$ updates that is exact on
all real inputs needs $\Omega(((n-j)dj)^{3/4}/M^{1/8})$ transfers
for $1\le j<n$, $j\le w$. Taking $d=w=n$ and $j=\lfloor n/2\rfloor$
recovers the square lower bound.

\begin{samepage}
\emph{The determinant.}
For suitable block directions $X,Y,Z$ of side $\lfloor n/3\rfloor$,
the third derivative of the determinant at invertible $A$ is
$\det(A)\operatorname{tr}(XYZ)$. Taking $Z=e_je_i^\top$ selects
$\det(A)(XY)_{ij}$. Differentiating the phases backwards in the proof
avoids storing the gradient.
\par\end{samepage}

\begin{theorem}[Determinant]\label{scalar}
For $3\le M\le n^2$, computing the determinant of an $n\times n$ matrix
as a formal rational function over any field requires
$\Omega(n^{9/4}/M^{1/8})$ transfers. The same bound holds in worst-case
expectation for adaptive real programs with $C^3$ operations and fixed
positive success probability on every input. Both bounds are tight
up to $n^{o(1)}$.
\end{theorem}

\section{Parallel computation and approximation}\label{scope}

Treat each of $P$ processors as a phase, counting initial inputs,
final outputs and words sent or received. If each handles at most
$B$ words,~\eqref{squareprice} gives $n^{9/4}\le PB^{9/8}$ for a
formal square product. Thus $B\ge n^2/P^{8/9}$ even with unlimited
local memory. For $P=n^{\rho+o(1)}\le n^{9/4}$,
$0\le\rho\le9/4$, a tiled algorithm matches the bound up to $n^{o(1)}$
while balancing the arithmetic.

\emph{Relative error.}
For $Z=XY$, returning zero gives squared error $\|Z\|_F^2$.
We require $\|\widehat Z-Z\|_F^2\le0.99\|Z\|_F^2$ with probability
at least $2/3$ on every input.
Cancellation can make $Z$ arbitrarily small.
At a zero product the program may simply return zero. We approach
it from different directions and use the leading terms of the tests
and outputs along one limiting path to form a polynomial. Its Hessian
recovers $\Omega(n^2)$ independent linear combinations of product entries.
For square matrices and $3\le M\le n^2$, this
forces $\Omega(n^{9/4}/M^{1/8})$ transfers in worst-case expectation
for finite trees of real field operations, comparisons and finitely
many fair random bits.

\emph{Rounded kernels.}
A binary32 output cannot meet this relative error guarantee on
arbitrarily small real products. But we can often certify the
schedule directly, as in Section~\ref{finite}. If a fixed schedule
of additions, subtractions and multiplications rounded to nearest
converges to $XY$ on every real input as precision and range grow,
its unrounded polynomial equals $XY$. With the same register budget
the transfer bounds hold at every precision. For a fixed finite family of
paths they hold in the worst case at sufficiently high precision.

With 32-bit words a decision tree could remember every input
entry in its control state. Suppose fast memory holds $o(n^2)$ bits
including control, and fix the output addresses. Require at most
$0.4\%$ relative error per entry only on $\pm1$ inputs for which
every exact output lies between 10 and 62. A deterministic
program using $O(n^2)$ transfers must sometimes make $\Omega(n^2)$
reads of previously read or written addresses, even with unlimited
scratch and free local computation. At side $65{,}536$ this rules out
one pass with up to 32 KiB of state. Whether accuracy alone
rules it out with 128 MiB remains open.

Charging for decisions gives a separate bound on work as precision
grows. For $b=\lceil n^{1/4}\rceil$ and independent uniform entries
in $\{0,\ldots,2^b-1\}/2^b$, returning multiples of $2^{-b}$ within
$2^{-b}$ of each product entry with constant probability requires
$\Omega(n^{9/4}/\log n)$ operations and binary decisions in an exact
real arithmetic tree. Thus even rounded answers
require the full arithmetic exponent at this precision.

OpenAI Codex assisted with research, writing and formalization.

\end{document}